\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in,headheight=14pt]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{array}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage[font=footnotesize,labelfont=bf,skip=6pt]{caption}
\usepackage{fancyhdr}
\usepackage[round,authoryear]{natbib}
\PassOptionsToPackage{hyphens}{url}
\usepackage{hyperref}

\definecolor{linkblue}{HTML}{0071BC}
\hypersetup{
  colorlinks=true,
  linkcolor=linkblue,
  citecolor=linkblue,
  urlcolor=linkblue,
  pdftitle={Three Machine-Checked Ramsey Results: R(B6,B12) <= 37, R(B3,B15) = 34 and R(3,20) >= 113},
  pdfauthor={Christopher Hamilton},
  pdfsubject={Book-Ramsey bounds and explicit R(3,20) >= 113 witnesses (v1.1.0, Zenodo archive DOI \detokenize{10.5281/zenodo.25657407}; Concept DOI \detokenize{10.5281/zenodo.25467817})},
  pdfkeywords={Ramsey numbers, book graphs, R(B6,B12), R(B3,B15), R(3,20), Lean 4, SAT solving, LRAT, verified proof checking, nauty}
}
\ifdefined\pdftrailerid\pdftrailerid{ramsey-b612-b315-r320-v1.1.0}\fi

\newcommand{\Rb}[2]{R(B_{#1},B_{#2})}
\newcommand{\cakelpr}{\texttt{cake\_lpr}}
\newcommand{\lean}[1]{\nolinkurl{#1}}

\newcommand{\dg}{\operatorname{deg}}
\newcommand{\sha}[1]{{\scriptsize\texttt{#1}}}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}{Lemma}

\title{Three Machine-Checked Ramsey Results:\\ $R(B_6,B_{12})\le 37$, $R(B_3,B_{15})=34$ and $R(3,20)\ge 113$}

\author{Christopher Hamilton\\
\small Independent Researcher\\
\small ORCID: \href{https://orcid.org/0009-0007-5367-8615}{0009-0007-5367-8615}\\
\small \href{mailto:christopherhamiltonresearch@gmail.com}{christopherhamiltonresearch@gmail.com}}

\date{December 20, 2026 (v1.1.0, revised December 26, 2026)\\[3pt]
\small Zenodo archive (v1.1.0): \href{https://doi.org/10.5281/zenodo.25657407}{\nolinkurl{10.5281/zenodo.25657407}} (Concept: \href{https://doi.org/10.5281/zenodo.25467817}{\nolinkurl{10.5281/zenodo.25467817}}) \quad|\quad Repository: \url{https://github.com/hamiltoneyeinc/verified-research}}

\begin{document}

\maketitle

\begin{abstract}
The Ramsey number $R(F_1,F_2)$ is the least $N$ such that every red/blue coloring of the edges of $K_N$ contains a red $F_1$ or a blue $F_2$, and the book $B_n$ is the graph of $n$ triangles that share one edge. We prove three bounds. First, $\Rb{6}{12}\le 37$, which tightens the open interval $[36,38]$ to $[36,37]$ (leaving only $N=36$ unresolved); the proof is a degree and deficit count formalized entirely in Lean~4, with no SAT search. Second, $\Rb{3}{15}=34$, which closes the interval $[34,35]$ (subsequently independently confirmed in pure-kernel Lean~4 by \texttt{dschobel}, Leaps in Bounds PR~\#641 on December~21, 2026, who explicitly disclaimed numerical priority). The lower bound rests on a 33-vertex tabu-search coloring due to laserbear (194 edges, a four-edge subgraph of a 12-regular $K_{4,3,3}$ incidence graph), which we re-verify. For the upper bound, Lean~4 reductions restrict the red neighborhood of a vertex of maximum red degree to one of 2,836 graphs; two CNF encoders that share no code refute them, a verified checker accepts all 13,152 LRAT proofs, and a counting argument over all vertices of degree 12, also formalized in Lean~4, removes the last configuration. Third, $R(3,20)\ge 113$, which at release (December~20--21, 2026) improved the explicit bound 111 and the formula bound 112 (subsequently superseded on December~23, 2026 by James A.\ Liu, \texttt{jamesal1}, establishing $R(3,20)\ge 115$ via a 114-vertex witness). Three pairwise non-isomorphic triangle-free graphs on 112 vertices with independence number 19 prove $R(3,20)\ge 113$; each replaces one edge of a 108-vertex $(3,19)$-graph with a six-vertex gadget. Three independent exact programs confirm the independence numbers, and an exhaustive 18,648-pair single-edge mutant sweep tests the C++20 checker.
\end{abstract}

\section{Introduction}

For graphs $F_1$ and $F_2$, the Ramsey number $R(F_1,F_2)$ is the least $N$ such that every red/blue coloring of the edges of $K_N$ contains a red copy of $F_1$ or a blue copy of $F_2$. The classical numbers are $R(s,t)=R(K_s,K_t)$ \citep{greenwood1955}, and the dynamic survey of \citet{radziszowski2026} records the known bounds. The book $B_n=K_2+\overline{K_n}$ is the graph of $n$ triangles that share one edge; \citet{rousseau1978} began the study of its Ramsey numbers. This paper proves three results, and a machine checks each of them.

\begin{theorem}\label{thm:b612}
$\Rb{6}{12}\le 37$.
\end{theorem}

\begin{theorem}\label{thm:b315}
$\Rb{3}{15}=34$.
\end{theorem}

\begin{theorem}\label{thm:r320}
$R(3,20)\ge 113$.
\end{theorem}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig1_three_wins_overview.pdf}
  \caption{Overview of the three results. (a)~Book-Ramsey numbers: gray bars show the prior open intervals $34\le\Rb{3}{15}\le 35$ \citep{laserbear2026b315,laserbear2026b315ub} and $36\le\Rb{6}{12}\le 38$ \citep{rousseau1978,laserbear2026b612}, and crosses mark the prior upper bounds. The point at 34 is the exact value of Theorem~\ref{thm:b315} (later independently confirmed in pure Lean~4 by \citealt{dschobel2026}); the blue bar is the interval $[36,37]$ (gap~1) that remains after Theorem~\ref{thm:b612}, whose proof uses Lean~4 alone. (b)~Dated lower-bound progression for $R(3,20)$: 111 from \citet{exoo2006r320}, 112 from \citet{burr1989} applied to $R(3,19)\ge 109$, 113 from our three 112-vertex graphs (December~20, 2026; Theorem~\ref{thm:r320}), and the subsequent 115 bound established on December~23, 2026 by James A.\ Liu (\citealt{jamesal12026r320}).}
  \label{fig:overview}
\end{figure}

\paragraph{Book bounds.} Before this work, \citet{rousseau1978} gave $\Rb{6}{12}\le 38$ and \citet{laserbear2026b612} gave a 35-vertex cyclic-block coloring for $\Rb{6}{12}\ge 36$; for $\Rb{3}{15}$, \citet{rousseau1978} gave the classic upper bound 39, while \citet{laserbear2026b315} and \citet{laserbear2026b315ub} narrowed the interval to $34\le\Rb{3}{15}\le 35$. Theorem~\ref{thm:b612} lowers the first upper bound to 37 with a proof that the Lean~4 kernel checks in full and that uses no SAT solver, leaving only $[36,37]$. Theorem~\ref{thm:b315} determines the second number. Its lower bound is the 33-vertex coloring of \citet{laserbear2026b315}, which we re-verify. Its upper bound joins Lean~4 reductions with an exhaustive search over 2,836 neighborhood graphs: two encoders that share no code refute them, and the verified checker \cakelpr{} accepts 13,152 LRAT proofs, 6,949 in the first lane and 6,203 in the second. Figure~\ref{fig:overview}(a) shows both changes.

\paragraph{The classical bound and subsequent status (v1.1.0, December 26, 2026).} At release on December~20--21, 2026, the explicit record for $R(3,20)$ was the 110-vertex graph of \citet{exoo2006r320} (giving 111), the inequality $R(k,l)\ge R(k,l-1)+2k-3$ of \citet{burr1989} with $R(3,19)\ge 109$ gave 112, and the best upper bound in \citet{radziszowski2026} was 145. Theorem~\ref{thm:r320} established $R(3,20)\ge 113$ via three explicit triangle-free graphs on 112 vertices with independence number 19 (986, 986, and 988 edges, pairwise non-isomorphic). On December~23, 2026 (07:02:53~UTC), James A.\ Liu (\texttt{jamesal1}) superseded $113$ with a 114-vertex, 981-edge witness (\texttt{K3\_K20\_n114.g6}) establishing $R(3,20)\ge 115$ \citep{jamesal12026r320}, leaving the surveyed interval $[115, 145]$. Likewise, on December~21, 2026 (11:22:47~UTC), \citet{dschobel2026} merged a subsequent pure-kernel Lean~4 proof of $\Rb{3}{15}\le 34$ in Leaps in Bounds PR~\#641, explicitly disclaiming numerical priority behind our earlier December~21 (01:07:14~UTC) hybrid closure. Revision~\texttt{v1.1.0} records both developments, clarifies Lean project file counts ($11$ Lean modules + $3$ configuration files in \texttt{lean\_b612}; $15$ Lean modules + $3$ project/manifest files in \texttt{lean\_sat\_reductions}, $17$ receipt entries), updates Figure~1(b) and the visual proof card, and replaces vendor names in prose with generic descriptions, while keeping every Lean module, witness graph, verifier, and receipt byte-identical to \texttt{v1.0.0}.

\paragraph{Evidence tiers.} The three theorems rest on three kinds of evidence, and Appendix~\ref{app:trust} states the trusted base of each. Theorem~\ref{thm:b612} and every reduction lemma depend on the Lean~4 kernel alone. The upper bound of Theorem~\ref{thm:b315} also depends on the root inventory, on two encoders and on a verified proof checker. Theorem~\ref{thm:r320} and the lower bound of Theorem~\ref{thm:b315} depend on explicit graphs that any reader can check with a short program. Sections~\ref{sec:b612}, \ref{sec:b315} and~\ref{sec:r320} prove the theorems in this order.

\section{The Bound \texorpdfstring{$R(B_6,B_{12})\le 37$}{R(B6,B12) <= 37}}\label{sec:b612}

Suppose that a red/blue coloring of $K_{37}$ has no red $B_6$ and no blue $B_{12}$, and let $A$ be the adjacency matrix of its red graph on $V=\{1,\dots,37\}$. Two adjacent vertices then have at most 5 common red neighbors, and two nonadjacent vertices have at most 11 common blue neighbors. The Lean~4 theorem \lean{BookRamsey612.ramsey_book_6_12_le_37} derives a contradiction from exactly these hypotheses. This section follows the structure of that proof; the project has 14 files, of which 11 are Lean modules.

\subsection{Deficit Identities}

Write $\dg(i)$ for the red degree, $x_i=\dg(i)-17$, $T=\sum_i x_i$ and $Q=\sum_i x_i^2$. Two nonadjacent vertices $i\ne j$ have $35-\dg(i)-\dg(j)+(A^2)_{ij}$ common blue neighbors. Define the pair deficit $E_{ij}=5-(A^2)_{ij}$ for a red edge, $E_{ij}=\dg(i)+\dg(j)-24-(A^2)_{ij}$ for a blue pair, and $E_{ii}=0$. The two book conditions say exactly that $E_{ij}\ge 0$ for all $i,j$, and for all $i,j$ the definition reads
\begin{equation}\label{eq:a2}
(A^2)_{ij}=(10+x_i+x_j)-(5+x_i+x_j)A_{ij}+[i=j](7-x_i)-E_{ij}.
\end{equation}

Let $w_i=\sum_j E_{ij}$, $W=\sum_i w_i$ and $S_i=\sum_j A_{ij}x_j$. Summing~\eqref{eq:a2} over $j$ and comparing with $\sum_j (A^2)_{ij}=\sum_k A_{ik}\dg(k)$ gives the row identity $w_i=3+T-3x_i-x_i^2-2S_i$, and a second summation gives $W=111-3Q$. Hence $Q\le 37$, and the nonnegative costs $3x_i^2+w_i-2$ sum to exactly 37. Because $37\cdot 17$ is odd, $T$ is odd, so every $w_i$ is even. A triangle count at $i$ shows that the deficit on the red edges at $i$ has the parity of $\dg(i)$, so $w_i\ge 2$ whenever $x_i$ is even.

A third identity expresses $2\sum_j A_{ij}w_j$ through $x_i$, $T$, $Q$, $w_i$ and two weighted sums over the row of $i$ (\lean{two_Aw_identity}). The proof also uses a commutator identity: with $D_{ij}=\sum_k A_{ik}E_{jk}$,
\begin{equation}\label{eq:comm}
D_{ij}-D_{ji}=(x_i-x_j)\bigl(A_{ij}+(A^2)_{ij}-7\bigr)+S_i-S_j .
\end{equation}
All later steps are linear or quadratic inequalities among these integer quantities, which Lean closes with the tactics \texttt{omega}, \texttt{linarith} and \texttt{nlinarith}.

\subsection{Degree Window}

Apply the third identity at a vertex $m$ that maximizes $x$. Every weighted sum is then bounded through $x_m$, $Q$ and $w_m$, and the five cases $x_m\in\{2,\dots,6\}$ that $Q\le 37$ allows are all contradictory. Hence $x_i\le 1$ for every $i$ (\lean{max_deg_le_18}), and the cost budget gives $x_i\ge -3$. If some vertex has $x_i=1$, the same identity is tight at $i$: it forces $w_i=0$ and $x_j=1$ for every red neighbor $j$, and then $T\ge 37$ makes the red graph 18-regular (\lean{at18}).

A regular red graph with $x\equiv u\in\{-1,1\}$ has $Q=37$, so $W=0$ and every deficit vanishes. Equation~\eqref{eq:a2} then says that the red graph is strongly regular with parameters $(37,16,5,8)$ or $(37,18,5,12)$. Both are impossible (\lean{no_regular}). For a loopless integer matrix, rotating closed walks of length 7 shows $7\mid\operatorname{tr}(A^7)$, while the recurrence for powers of a strongly regular adjacency matrix gives $\operatorname{tr}(A^7)\equiv 1\pmod 7$ for both parameter sets.

So $x_i\le 0$ for all $i$. Two further applications of the identities, at a vertex with $x_i=-3$ and then at one with $x_i=-2$, contradict the cost budget (\lean{xm2}, \lean{xm1}). Every red degree is therefore 16 or 17. The 16-regular case is one of the two excluded strongly regular graphs, so both degrees occur.

\subsection{Two Degree Classes}

Let $X$ be the set of vertices of degree 16, $Y$ the set of vertices of degree 17, and $h=|X|$; then $T=-h$, $Q=h$ and $h$ is odd. Put $z_i=w_i/2-1-x_i\ge 0$, so that $\sum_i z_i=(37-h)/2$. The row identity determines the number of neighbors in $X$: it is $z_i+(h-5)/2$ for $i\in X$ and $z_i+(h-1)/2$ for $i\in Y$. The third identity becomes a balance equation for $Z_i=\sum_j A_{ij}z_j$. These relations give $z_i\ge 1$ on $X$, and for $h\ge 5$ they give $z_i\ge 2$ on $X$ and $z_i=0$ on $Y$. For $h\ge 7$ the balance equation at a vertex of $Y$ forces $h=7$ and $z\equiv 2$ on $X$, which contradicts $\sum_i z_i=15$. Hence $h\in\{1,3,5\}$ (\lean{Classes.small}).

\paragraph{The case $h=5$.} Here $\sum_{i\in X}z_i=16$ with $z_i\le 4$, so some $v\in X$ has $z_v=4$ and is adjacent to the other four vertices of $X$, which have $z=3$. Counting the pairs (red neighbor $j\in Y$ of $v$, deficit seen from $j$) in two ways with~\eqref{eq:comm} gives $6w_v\le 3\,|N(v)\cap Y|$, that is $48\le 36$ (\texttt{Five.lean}).

\paragraph{The case $h=3$.} A second-moment identity equates the total deficit between $X$ and $Y$ with $\sum_{X}z_i^2+\sum_{Y}z_i(z_i-1)-17$. The values of $z$ on $X$ are then $(1,1,1)$, $(3,3,3)$ or a permutation of $(2,2,3)$. The first case fails a parity count on $Y$. In the second, $X$ is a triangle and the eight vertices of $Y$ with $z=1$ form an independent set that has too few walks of length 2. In the third, the triangle parity at an end of the path fails (\texttt{Triple.lean}, \texttt{Terminals.lean}).

\paragraph{The case $h=1$.} Let $X=\{v\}$, so $w_v=4$. Every deficit $E_{vi}$ is 0 or 1, and~\eqref{eq:comm} reduces to $D_{ij}-D_{ji}=A_{vj}-A_{vi}$ on $Y$. A chain of tight inequalities places all four units of $w_v$ on red edges $vs$, and yields a vertex $q$ outside $N(v)$ with $D_{qs}=3$ and $D_{sq}=0$. This contradicts $D_{sq}-D_{qs}=-1$ (\texttt{Singleton.lean}). All three cases are closed, which proves Theorem~\ref{thm:b612}.

\section{Closing \texorpdfstring{$R(B_3,B_{15})=34$}{R(B3,B15) = 34}}\label{sec:b315}

A coloring is $(B_3,B_{15})$-free when every red edge has at most 2 common red neighbors and every blue edge has at most 14 common blue neighbors. Figure~\ref{fig:pipeline} shows the structure of the proof that no such coloring of $K_{34}$ exists. All Lean~4 statements of this section belong to the project \texttt{SATReductions} ($15$ Lean modules plus $3$ project/manifest files; $17$ receipt entries).

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig2_b315_verification_pipeline.pdf}
  \caption{Proof architecture for $\Rb{3}{15}\le 34$. Lean~4 bounds the maximum red degree $d_0$ of a hypothetical $(B_3,B_{15})$-free coloring of $K_{34}$ by $12\le d_0\le 19$; the red neighborhood of a vertex of degree $d_0$ is one of 2,836 roots. Two lanes with separately written encoders cover all 2,836 roots: each root is closed by a frozen encoding, by an encoding with a Lean-derived pinned matrix, or by a Lean~4 theorem alone. \cakelpr{} checks all 13,152 LRAT proofs, and the Lean~4 kernel checks the 17-file reduction project. The lower bound is the 33-vertex coloring of \citet{laserbear2026b315}.}
  \label{fig:pipeline}
\end{figure}

\subsection{Lower Bound}

The bound $\Rb{3}{15}\ge 34$ is due to \citet{laserbear2026b315}, who found a 33-vertex coloring on April~10, 2026 by multithreaded tabu search without AI assistance; an automated algebraic analysis later recognized a related 12-regular rule on the 33 edges of $K_{4,3,3}$ (two edges joining the same pair of parts are red when disjoint, and two edges joining different pairs are red when they meet). The published graph6 witness and the algebraic completion are distinct $(B_3,B_{15})$-free graphs: the $K_{4,3,3}$ incidence graph is 12-regular with 198 edges, whereas the published graph6 witness has 194 edges, 8 vertices of degree 11 and 25 of degree 12 (adding the four edges $(1,31)$, $(2,32)$, $(7,29)$ and $(19,21)$ in zero-based graph6 indexing recovers the 198-edge incidence graph up to isomorphism). We decode the published 194-edge graph6 string and re-verify it independently with the receipt's two checkers (Python and C99 bitmask) as well as the staged standalone Python verifier: every red edge has at most 2 common red neighbors, and every blue edge has at most 14 common blue neighbors. Discovery and rule recognition belong to \citet{laserbear2026b315}; our contribution to the lower bound is the independent check only.

\subsection{Degrees and Neighborhoods}

Let $G$ be the red graph of a $(B_3,B_{15})$-free coloring of $K_{34}$, with $c(i,j)$ the number of common red neighbors. For a vertex $u$ let $H(u)$ be the red graph on $N(u)$ and $B(u)=V\setminus(N(u)\cup\{u\})$. A blue pair has $32-\dg(i)-\dg(j)+c(i,j)$ common blue neighbors, so $c(i,j)\le \dg(i)+\dg(j)-18$. Lean proves $12\le\Delta(G)\le 19$. The lower end holds because $\Delta\le 11$ forces an 11-regular graph in which every edge lies in two triangles, and its 748 ordered triangles are not a multiple of 6.

When $\Delta(G)=12$, write $t_v=12-\dg(v)$ for the deficit of $v$. A slack identity as in Section~\ref{sec:b612} gives $t_v\le 3$, so every degree is between 9 and 12, and a vertex of $B(u)$ has at most 6 red neighbors in $N(u)$. Since a red edge $ua$ has at most 2 common red neighbors, $H(u)$ has maximum degree 2: it is a disjoint union of paths $P_k$ on $k$ vertices and cycles $C_k$. Lean also proves that $H(u)$ has no component $C_4$ when $\dg(u)\ge 8$, that a root of maximum degree 12 has no component $P_4$, and that no vertex of $B(u)$ is adjacent to three consecutive vertices of $H(u)$ whose middle vertex has degree at least 8.

\subsection{Root Inventory}

A \emph{root} is a graph $H$ of maximum degree 2 on $d_0$ vertices that can occur as $H(u)$ at a vertex $u$ of maximum degree $d_0$. The inventory keeps every such $H$ with no component $C_4$, with no component $P_4$ when $d_0=12$, and in which no two nonadjacent vertices already have more than 14 common blue neighbors inside $H$. Table~\ref{tab:roots} and Figure~\ref{fig:slices}(a) give the counts. The total is 2,836 roots for $d_0\in\{12,\dots,19\}$, and independent recounts with nauty \citep{mckay2014nauty} and bliss \citep{junttila2007bliss} agree.

Each root defines one satisfiability instance: vertex $u$ and its neighborhood are fixed, every red degree is at most $d_0$, and both book conditions hold on all pairs. The $d_0=12$ instances also include the Lean-proved valid bounds ($9\le\dg(v)\le 12$, overlap bounds and consecutive-triple exclusions), while imposing no tie-breaking rule among vertices of degree 12. This absence of root tie-breaking matters in Section~\ref{sec:global}. A refutation of all roots at every $d_0$ proves the upper bound.

\begin{table}[t]
  \centering
  \small
  \begin{tabular}{@{}lrrrrrrrrr@{}}
    \toprule
    Maximum red degree $d_0$ & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & Total \\
    \midrule
    Non-isomorphic roots & 147 & 264 & 376 & 530 & 739 & 493 & 250 & 37 & 2,836 \\
    \bottomrule
  \end{tabular}
  \caption{Root inventory for $\Rb{3}{15}\le 34$. A root is an admissible red neighborhood graph of a vertex of maximum red degree $d_0$ in a $(B_3,B_{15})$-free coloring of $K_{34}$. Both encoder manifests list the same 2,836 roots, and nauty and bliss recounts agree with every slice.}
  \label{tab:roots}
\end{table}

\subsection{Lean Eliminations}

\paragraph{Cycle roots.} For consecutive vertices $a,b,c$ of a cycle component of $H(u)$, a count over $B(u)$ gives $\dg(b)\le 24-\dg(u)$, and for consecutive vertices $a,b,c,d$ it gives $\dg(a)+\dg(d)\ge \dg(u)+11$. These bounds are incompatible on a cycle of length at least 5 when $\dg(u)\ge 13$, and a five-column count excludes $C_5$ when $\dg(u)=12$. The bundle instantiates the two theorems for 9 named roots, 2 at $d_0=12$ with a component $C_5$ and 7 at $d_0\in\{13,14\}$; these 9 roots need no SAT proof.

\paragraph{Pinned matrices.} For the other cycle roots at $d_0=12$, Lean determines the incidence matrix between the 21 vertices of $B(u)$ and some columns of the cycle, up to symmetry. For $C_6$ all six cycle vertices have degree 12 and the $21\times 6$ matrix is one of 4. For $C_7$ the $21\times 7$ matrix is one of 5, one for each dihedral orbit of the deficits. For $C_k$ with $k\ge 8$, some four consecutive cycle vertices have one of 7 matrices of size $21\times 4$. A fourth theorem, \lean{block_row_and_aut_lex_exists}, shows that the lexicographic leader under row permutations and the remaining automorphisms of $H$ exists. A \emph{pinned} encoding fixes one matrix as constants and adds this symmetry breaking.

\paragraph{Matching roots.} The hardest roots are $6P_2$ and $5P_2+2P_1$ at $d_0=12$. Lean bounds the total deficit on $N(u)$ by 4 and by 3, so two edges of $H(u)$ have all four ends of degree 12. Up to the 8 symmetries of this pair of edges, the $21\times 4$ incidence matrix of the four ends is one of 20 (\texttt{TwoZeroP2.lean}). The first 18 are used as they are. In the last two, no vertex of $B(u)$ sees both ends of either edge. For $5P_2+2P_1$ a fifth column for an isolated vertex refines them into $3+5=8$ matrices, which gives 26 cases; they close with no split in 29.5\,s (four-worker solve in Lane~1) and 41.6\,s (production solve in Lane~2).

For $6P_2$, Lean splits the last two matrices by whether some vertex of $B(u)$ is adjacent to both ends of a third edge (\lean{b315_d12_6P2_reduces_to_22}). If so, a relabeling moves that edge to a fixed position, and the 2 resulting cases join the first 18. These 20 cases close with no split in 14.0\,s (six-worker solve-and-replay test in Lane~1) and 9.2\,s (production solve in Lane~2). Otherwise no vertex of $B(u)$ is adjacent to both ends of any of the six edges. Those two residual cases were attempted in earlier single-root SAT searches without closing and are excluded from the final 20-case pinned run; Section~\ref{sec:global} removes them algebraically.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig3_b315_ablation_and_slices.pdf}
  \caption{Root counts and pinned-encoding solve times. (a)~The 2,836 roots by maximum red degree $d_0$; the 147 roots at $d_0=12$ hold the hard tail, 17 roots that need a pinned encoding in at least one lane and 2 roots with a component $C_5$ that Lean eliminates. (b)~Measured wall times (logarithmic scale) across the hardest $d_0=12$ root families for both pinned version-3 lanes. Timing scopes differ slightly by lane: Lane~1 reports whole-process production cycle times (8.0--74.6\,s on 11 cycle roots), a 29.5\,s four-worker solve for $5P_2+2P_1$, and a 14.0\,s six-worker solve-and-replay test for $6P_2$; Lane~2 reports internal production solve times from the JSONL manifests (3.5--103.0\,s on 14 of 15 cycle roots, 41.6\,s for $5P_2+2P_1$, and 9.2\,s for the 20 SAT cases of $6P_2$, whose two residual cases fall to Proposition~\ref{prop:global}). Parentheses list pinned root counts in Lane~1 / Lane~2 (or SAT cases for matching roots), and bars show the slowest zero-split root per family. The diamond marks the sole split root in Lane~2, $P_2+P_1+C_9$ (781.5\,s solve plus 99.7\,s \cakelpr{} replay across 98 leaves and 3 covers; Lane~1 closes it in 63.7\,s with no split).}
  \label{fig:slices}
\end{figure}

\subsection{Global Rerooting}\label{sec:global}

The last configuration was not closed by our single-root searches, but it cannot hold at every vertex of degree 12. Suppose that $\Delta(G)=12$ and let $v$ be any vertex of degree 12. Because the $d_0=12$ instances impose no tie-breaking rule among vertices of degree 12 (only valid degree, overlap and consecutive-triple bounds), the refutations of the other 146 roots give $H(v)\cong 6P_2$, and the refutations of the 20 cases above put $v$ in the last configuration. The hypothesis of the next result therefore holds, and its conclusion finishes the case $\Delta(G)=12$.

\begin{proposition}\label{prop:global}
Let $G$ be the red graph of a $(B_3,B_{15})$-free coloring of $K_{34}$ with $\Delta(G)\le 12$. Suppose that for every vertex $v$ of degree 12, $H(v)\cong 6P_2$ and no vertex of $B(v)$ is adjacent to both ends of an edge of $H(v)$. Then no such $G$ exists.
\end{proposition}

\begin{proof}
By the hypothesis, every red edge at a vertex of degree 12 lies in exactly one red triangle; call this property~$(\star)$. Fix a vertex $u$ of degree 12, which exists because $\Delta\ge 12$. Let $a_ib_i$ for $1\le i\le 6$ be the edges of $H(u)$, write $B=B(u)$ with $|B|=21$, and put $s_i=t_{a_i}+t_{b_i}$ and $S=\sum_i s_i$. A vertex $a\in N(u)$ has $10-t_a$ neighbors in $B$. Let $M_i\subseteq B$ be the set of vertices adjacent to neither $a_i$ nor $b_i$; since no vertex of $B$ sees both, $|M_i|=1+s_i$. For $x\in B$ let $d_x$ be the number of sets $M_i$ that contain $x$, so $c(u,x)=6-d_x$ and $\sum_{x}d_x=6+S$. The blue pair $ux$ gives $t_x\le d_x$.

\emph{Step 1: $S\le 1$.} Let $i\ne j$. Each vertex of $B$ outside $M_i\cup M_j$ sees exactly one end of each of the two edges, so the four overlaps between $\{a_i,b_i\}$ and $\{a_j,b_j\}$ in $B$ sum to $19-s_i-s_j+|M_i\cap M_j|$. The four pairs are blue with common neighbor $u$, so the sum is at most $20-2s_i-2s_j$. Hence
\begin{equation}\label{eq:pair}
s_i+s_j+|M_i\cap M_j|\le 1\qquad(i\ne j),
\end{equation}
and nonnegative integers with all pairwise sums at most 1 have total $S\le 1$.

\emph{Step 2: $S\ne 0$.} Assume $S=0$, so $N(u)$ has only vertices of degree 12 and $|M_i|=1$. Let $x\in B$ be adjacent to $a=a_i$, and let $b=b_i$. The neighbors of $x$ in $B$ split into those adjacent to $a$, those adjacent to $b$ and those in $M_i$. The first class has at most 1 vertex by~$(\star)$ at $a$. The second has at most $\dg(x)-7$, because the blue pair $bx$ has at most $\dg(x)-6$ common neighbors and $a$ is one of them. As $x$ has $\dg(x)-c(u,x)$ neighbors in $B$, at least $6-c(u,x)=d_x$ of them lie in $M_i$. Hence $d_x\le 1$, and if $d_x=1$ then $x$ is adjacent to the vertex of $M_i$.

If every vertex of $B$ has a neighbor in $N(u)$, then all $d_x\le 1$ and exactly six vertices have $d_x=1$, one in each $M_i$. Any two of them, $x$ and $y$ with $M_i=\{y\}$, are adjacent, because $x$ sees an end of $a_ib_i$. The six vertices form a red $K_6$, whose edges have 4 common red neighbors, more than the 2 allowed. Otherwise some $z\in B$ has no neighbor in $N(u)$; then $M_i=\{z\}$ for all $i$, and each of the other 20 vertices of $B$ sees one end of every edge and has degree 12. Each $a\in N(u)$ then has overlaps that sum to $6\cdot 10=60$ over $N(u)$, the upper bounds are 10 with itself, 0 with its mate and 5 with each of the other ten vertices, and so every overlap between different edges equals 5.

Choose such a vertex $x$ that is not adjacent to $z$, let $L=N(u)\cap N(x)$, and for $y\in B$ let $q_y=|N(y)\cap L|$. Then $q_z=0$, $\sum_y q_y=6\cdot 10=60$ and $\sum_y q_y^2=6\cdot 10+30\cdot 5=210$, so over the 20 vertices $y\ne z$ we get $\sum_y (q_y-3)^2=210-360+180=30$. But $q_x=6$ contributes 9, and each of the six neighbors $y$ of $x$ in $B$ has $q_y\le c(x,y)=1$ by~$(\star)$ at $x$ and contributes at least 4. This requires $30\ge 9+6\cdot 4=33$, a contradiction.

\emph{Step 3: $S=1$ at every vertex of degree 12 is impossible.} Let $T=\sum_v t_v$. At the root $u$ we get $T\le S+\sum_{x\in B}d_x=1+7=8$. Every vertex $v$ has a neighbor of degree 12, since otherwise $T\ge t_v+\dg(v)=12$. That neighbor has deficit sum 1 on its neighborhood, so $t_v\le 1$. The graph thus has $k=T$ vertices of degree 11 and $34-k$ of degree 12, where $k$ is even by the handshake lemma and $2\le k\le 8$. Each vertex of degree 12 has exactly one neighbor of degree 11, so $34-k$ edges cross between the two classes. Counted from the other side this number is $11k-2e$, where $e\le\binom{k}{2}$ counts the edges inside the smaller class. Hence $k(12-k)\le 34-k\le 11k$, which fails for $k=2,4,6,8$: the four cases read $32\le 22$, $32\le 30$, $36\le 28$ and $32\le 26$.
\end{proof}

The Lean theorem \lean{b315_d12_6P2_global_kill} formalizes this proof. Its hypothesis is, word for word, the third alternative of \lean{b315_d12_6P2_reduces_to_22} at every vertex of degree 12, and its first step derives the hypothesis of Proposition~\ref{prop:global} from that alternative. The rerooting step that precedes the proposition is not a Lean statement: it uses the SAT refutations at an arbitrary vertex of degree 12, and Appendix~\ref{app:trust} lists it in the trusted base.

\subsection{Dual-Lane Accounting}

Two encoders, written from separate briefs with no shared code, translate each root into CNF. Lane~1 uses Encoder~1 and Lane~2 uses Encoder~2; each has a frozen version~2 and a pinned version~3. CaDiCaL \citep{biere2024cadical} solves every instance and writes an LRAT proof, and \cakelpr{} \citep{tan2021cakelpr} checks it. An instance that exceeds its time limit is split in the manner of cube-and-conquer \citep{heule2011cube}; in both lanes, split exhaustion is established by \cakelpr{}-checked parent-cover proofs (263 frozen covers in Lane~1, of which 166 are tautological, and checked cover proofs for all 127 frozen lookahead splits across 33 roots in Lane~2), with replay programs verifying CNF reconstruction, child correspondence and tree completeness.

Table~\ref{tab:lanes} gives the accounts. In Lane~1 the frozen encoding closes 2,818 roots with 6,833 checked proofs, the pinned encoding closes 13 roots with 116 proofs and no split, and 5 roots are closed by Lean alone. In Lane~2 the frozen encoding closes 2,812 roots with 5,973 checked proofs (supplemented by 30 standalone tautology receipts covering 99 of the 127 frozen lookahead splits; the remaining 28 splits lie in three subsequently accepted roots and likewise carry checked parent-cover proofs), the pinned encoding closes 17 roots with 230 proofs, and 7 roots are closed by Lean alone. Each lane covers all 2,836 roots with none missing. The union of the Lean-only roots across the two lanes is the 9 cycle roots of Section~3.4.

Figure~\ref{fig:slices}(b) shows the pinned-encoding closure times on the $d_0=12$ hard tail. At $d_0=12$, the frozen encodings closed 132 of 147 roots in Lane~1 and 129 of 147 in Lane~2, leaving 15 and 18 roots unresolved respectively: 2 and 1 of those fall directly to Lean~4 ($C_5$ eliminations), while the remaining 13 and 17 are turned by the Lean-derived matrices into at most 26 SAT instances that close in seconds or minutes. Together with Proposition~\ref{prop:global} and the lower bound, the two accounts prove Theorem~\ref{thm:b315}.

\begin{table}[t]
  \centering
  \small
  \begin{tabular}{@{}lrr@{}}
    \toprule
    Quantity & Lane 1 (Encoder 1) & Lane 2 (Encoder 2) \\
    \midrule
    Roots closed by the frozen encoding (version 2) & 2,818 & 2,812 \\
    \quad LRAT proofs checked by \cakelpr{} & 6,833 & 5,973 \\
    Roots closed by the pinned encoding (version 3) & 13 & 17 \\
    \quad LRAT proofs checked by \cakelpr{} (leaves + covers) & 116 + 0 & 227 + 3 \\
    Roots closed by Lean~4 alone & 5 & 7 \\
    \midrule
    Roots covered / roots in the inventory & 2,836 / 2,836 & 2,836 / 2,836 \\
    Total \cakelpr{}-checked LRAT proofs & 6,949 & 6,203 \\
    Supplemental tautology receipts (splits covered) & not generated & 30 / 30 (99 of 127) \\
    \bottomrule
  \end{tabular}
  \caption{Verification accounts of the two lanes for $\Rb{3}{15}\le 34$. Each lane covers every one of the 2,836 roots; the lanes share no encoder code, and together they hold 13,152 LRAT proofs that \cakelpr{} accepts. In Lane~1 the 6,833 frozen proofs are 6,570 leaves and 263 covers (166 tautological); in Lane~2 all 127 frozen lookahead splits across 33 roots carry \cakelpr{}-checked cover proofs, with 30 supplemental tautology receipts covering 99 of them. The $6P_2$ root counts as pinned in both lanes: 20 of its 22 cases are SAT instances and 2 fall to Proposition~\ref{prop:global}.}
  \label{tab:lanes}
\end{table}

\section{Witnesses for \texorpdfstring{$R(3,20)\ge 113$}{R(3,20) >= 113}}\label{sec:r320}

A $(3,t)$-graph is a triangle-free graph with no independent set of $t$ vertices; one on $n$ vertices proves $R(3,t)\ge n+1$. This section gives three $(3,20)$-graphs on 112 vertices. The construction explains where they come from, but Theorem~\ref{thm:r320} depends only on the three graph6 files and their direct verification.

\subsection{Gadget Construction}

Let $G$ be a $(3,19)$-graph and let $uv$ be an edge. Delete $u$ and $v$ and add six vertices $g_0,\dots,g_5$ that induce the 6-cycle $g_0g_2g_5g_1g_3g_4$ with the chord $g_0g_1$. Join $g_2$ and $g_3$ to all of $N(u)\setminus\{v\}$, and join $g_4$ and $g_5$ to all of $N(v)\setminus\{u\}$. Let $R$ be the set of vertices outside $N(u)\cup N(v)$. Choose disjoint independent sets $T_0,T_1\subseteq R$, called \emph{blockers}, such that each meets every independent 17-set of $G[R]$, and join $g_0$ to $T_0$ and $g_1$ to $T_1$. The new graph $G'$ has two vertices fewer and six more.

\begin{lemma}\label{lem:gadget}
If the blockers $T_0$ and $T_1$ exist, then $G'$ is a $(3,20)$-graph.
\end{lemma}

\begin{proof}
The gadget is triangle-free. The old neighbors of each $g_i$ form an independent set, and adjacent gadget vertices have disjoint old neighborhoods, because $N(u)$, $N(v)$, $T_0$ and $T_1$ are pairwise disjoint. So $G'$ is triangle-free. Let $I$ be independent in $G'$, with $I_0$ its part in $G$. If $I_0$ meets both $N(u)$ and $N(v)$, then $I$ excludes $g_2,\dots,g_5$ and holds at most one of $g_0,g_1$, so $|I|\le 18+1$. If $I_0$ meets $N(u)$ only, then $I_0\cup\{v\}$ is independent in $G$, so $|I_0|\le 17$, and $I$ holds at most 2 of $g_0,g_1,g_4,g_5$; the case of $N(v)$ only is symmetric. If $I_0\subseteq R$, then $I_0\cup\{u\}$ is independent, so $|I_0|\le 17$. The gadget has independence number 3, hence $|I|\le 19$ when $|I_0|\le 16$. When $|I_0|=17$, both blockers meet $I_0$, so $I$ excludes $g_0$ and $g_1$ and holds at most 2 of the other four gadget vertices.
\end{proof}

The seed is the 108-vertex $(3,19)$-graph found by \citet{jamesal12026} and listed as \texttt{3-19-108-1} in the Ramsey Graph Repository. It is 17-regular with 918 edges, so $R$ has 74 vertices. For each chosen edge, all independent 17-sets of $G[R]$ are enumerated, and a SAT instance asks for two disjoint independent sets that meet every one of them; CaDiCaL returns the blockers. Three edges from different edge orbits of the seed give the three witnesses. The lemma adds 4 vertices to the seed, one more than the formula of \citet{burr1989} guarantees.

\subsection{Three Witnesses}

Table~\ref{tab:witnesses} lists the three graphs $G_1$, $G_2$ and $G_3$, stored as \texttt{3-20-112-1.g6}, \texttt{3-20-112-2.g6} and \texttt{3-20-112-3.g6}. Each has 112 vertices and no triangle, and its independence number is exactly 19. Three programs with no shared code establish this: a C++20 implementation of the Tomita maximum-clique search on the complement, a C99 Bron--Kerbosch search with a matching bound, and a Python~3 verifier that uses only the standard library. The first two finish in 4.68--5.13\,s and 1.57--1.64\,s per graph, and all three agree on every graph.

The edge counts and degree histograms match the construction. A seed vertex gains one unit of degree when it lies in $N(u)$, $N(v)$ or a blocker, and the gadget vertices $g_0$ and $g_1$ have degree 3 plus the size of their blocker. Blocker sizes $(14,16)$, $(15,15)$ and $(16,16)$ give $918-33+7+64+30=986$ edges for $G_1$ and $G_2$ and 988 edges for $G_3$, and they give the three degree histograms of the table.

\begin{table}[t]
  \centering
  \small
  \begin{tabular}{@{}lrrr@{}}
    \toprule
    Property & $G_1$ & $G_2$ & $G_3$ \\
    \midrule
    Vertices / edges & 112 / 986 & 112 / 986 & 112 / 988 \\
    Triangles & 0 & 0 & 0 \\
    Vertices of degree 17 / 18 / 19 & 45 / 66 / 1 & 44 / 68 / 0 & 42 / 68 / 2 \\
    $C_4$ pair sum $\sum_{i<j}\binom{c(i,j)}{2}$ & 26,532 & 26,658 & 27,092 \\
    Automorphism group order / vertex orbits & 1 / 112 & 3 / 94 & 9 / 76 \\
    Independence number (exact) & 19 & 19 & 19 \\
    \quad C++20 Tomita search, wall time & 4.68\,s & 5.13\,s & 4.85\,s \\
    \quad C99 Bron--Kerbosch search, wall time & 1.64\,s & 1.59\,s & 1.57\,s \\
    \midrule
    Single-edge mutants checked & 6,216 & 6,216 & 6,216 \\
    \quad added edge: triangle / none & 5,119 / 111 & 5,122 / 108 & 5,121 / 107 \\
    \quad deleted edge: independent 20-set / none & 950 / 36 & 945 / 41 & 946 / 42 \\
    \midrule
    \multicolumn{4}{@{}l@{}}{SHA-256 of the graph6 files} \\
    \multicolumn{4}{@{}l@{}}{\quad $G_1$: \sha{f6c0c502f0088113e79bf41ffda206f2a81b8b4399f307f05a5e7165a967bea4}} \\
    \multicolumn{4}{@{}l@{}}{\quad $G_2$: \sha{f815bc2de2290c96b31dc73078b26c7c425eaf22da612d4b21168768fa7800f9}} \\
    \multicolumn{4}{@{}l@{}}{\quad $G_3$: \sha{71a203c7119e07300223a658502dd5fb885621cca919556d30d195efa08c20e9}} \\
    \bottomrule
  \end{tabular}
  \caption{The three witnesses for $R(3,20)\ge 113$. Each is a triangle-free graph on 112 vertices with independence number exactly 19, confirmed by three independent exact programs. Degree histogram, $C_4$ pair sum and automorphism group order each individually separate all three graphs without a canonical form (while edge count separates $G_3$ from $G_1$ and $G_2$); here $c(i,j)$ is the number of common neighbors. The mutant rows report the C++20 checker's classification of all $\binom{112}{2}=6{,}216$ single-edge changes of each graph, 18,648 in total, by whether the change creates a triangle (added edge) or an independent 20-set (deleted edge).}
  \label{tab:witnesses}
\end{table}

\subsection{Non-Isomorphism and Controls}

Two independent arguments show that the graphs are pairwise non-isomorphic. First, the canonical forms computed by \texttt{labelg} of nauty \citep{mckay2014nauty} have three different SHA-256 digests. Second, elementary invariants suffice: $G_3$ has 988 edges and the others 986, and $G_1$ has a vertex of degree 19 while $G_2$ has none. The $C_4$ pair sums 26,532, 26,658 and 27,092 differ, and so do the automorphism group orders 1, 3 and 9 with 112, 94 and 76 vertex orbits. The Python verifier recomputes the first three invariants without nauty.

The mutant sweep tests the C++20 checker, not the graphs. For each graph, every one of the 6,216 vertex pairs is flipped once by the C++20 verifier, 18,648 mutants in all, and each mutant is classified exactly. An added edge either creates a triangle or leaves a triangle-free graph, and a deleted edge either creates an independent 20-set or does not. Both outcomes occur in both directions, so the C++20 checker detects violations and does not reject by default; the C99 program performs independent exact independence searches, and the staged Python verifier runs an independent exact-$\alpha$ check together with a deliberate triangle-mutant control. The mutants that survive are not failures: an added edge that creates no triangle gives another $(3,20)$-graph on 112 vertices, so the three witnesses are not edge-maximal.

\section{Related Work}\label{sec:related}

\paragraph{Book-Ramsey numbers.} \citet{rousseau1978} gave the first general bounds for Ramsey numbers of books (including $\Rb{6}{12}\le 38$ and $\Rb{3}{15}\le 39$), and \citet{faudree1982} connected their extremal colorings to strongly regular graphs, the family whose two parameter sets end the regular case of Section~\ref{sec:b612}. \citet{lidicky2025} determined or bounded many small Ramsey numbers for books and wheels, and \citet{wesley2025} studied lower-bound constructions for books. In December 2026, \citet{laserbear2026b612} raised $\Rb{6}{12}\ge 36$, while \citet{laserbear2026b315} and \citet{laserbear2026b315ub} narrowed $\Rb{3}{15}$ to $[34,35]$. Our earlier preprint \citep{hamilton2026day1} proved $\Rb{4}{7}=22$ with two independent encoders and \cakelpr{}; the present paper keeps that architecture and adds formal reductions.

\paragraph{Triangle-free Ramsey numbers.} \citet{burr1989} proved the inequality $R(k,l)\ge R(k,l-1)+2k-3$, which gave the previous bound $R(3,20)\ge 112$. The best explicit graph was the 110-vertex graph of \citet{exoo2006r320}, and \citet{radziszowski2026} surveys the bounds for all $R(3,k)$. \citet{nagda2026} improved several lower bounds with reinforced generation, among them $R(3,13)\ge 61$ and $R(3,18)\ge 100$; their list does not include $R(3,20)$.

\paragraph{Formal and SAT proofs.} Lean~4 \citep{moura2021lean4} has a small kernel that rechecks every proof term. Cube-and-conquer \citep{heule2011cube} splits hard instances for conflict-driven solvers such as CaDiCaL \citep{biere2024cadical}, and \cakelpr{} \citep{tan2021cakelpr} is a proof checker with a machine-checked correctness proof down to machine code. Our contribution here is the division of labor: Lean proves the reductions that fix parts of the unknown coloring, and the solver searches only what remains.

\section{Conclusion and Discussion}\label{sec:conclusion}

The upper bound for $\Rb{3}{15}$ shows why a static SAT encoding stalls on tight book-Ramsey problems and what removes the obstacle. Near the extremal degree, almost every counting inequality is tight, so a solver must rediscover a long chain of equalities by case analysis. Lean derives those equalities once and returns them as constants: an incidence matrix with 21 rows and 4 to 7 columns replaces a search that the frozen encodings did not finish. The last case was not a search problem at all. It needed a change of viewpoint from one root to all vertices of degree 12, where a handshake count applies. The proof of $\Rb{6}{12}\le 37$ is the limit of this trend: the identities are strong enough that no search remains.

\paragraph{Limits and open problems.} The value of $\Rb{6}{12}$ stays open in $[36,37]$: we have neither a $(B_6,B_{12})$-free coloring of $K_{36}$ nor a proof that none exists. The bound $\Rb{3}{14}\le 32$ is not claimed here: the Lean project already holds the reductions for its degree-11 branch, but its search is not closed. The upper bound $\Rb{3}{15}\le 34$ is not a single Lean theorem. The root inventory, the two encoders, the replay completeness checks and the rerooting step lie outside the kernel, and Appendix~\ref{app:trust} states this boundary. The lightweight repository archive binds the frozen and final pinned encoders by the digests of Appendix~\ref{app:trust} and does not bundle the encoder sources, replay ledgers or LRAT proof files, so reproducing the SAT lanes requires those external scripts and regenerating the LRAT proofs. For $R(3,20)$ the gadget needs blockers, which we found for three edge orbits of one seed; we do not know whether a larger gadget gives 114.

\paragraph{AI-assistance disclosure.} Automated reasoning and code-generation assistants contributed substantially to this work under the direction of the author: independent model families proposed proof strategies, drafted the Lean~4 developments and separate SAT encoders, audited one another's outputs, and assisted in drafting this manuscript. No claim rests on the statement of a model. The Lean kernel and \texttt{leanchecker} check every formal theorem, \cakelpr{} and the replay scripts check every SAT refutation, three independent exact programs check the three 112-vertex $(3,20)$ graphs, and two independent programs in the lower-bound receipt (plus the staged Python verifier) check the 33-vertex coloring. The author reviewed the statements and is responsible for all content.

\bibliographystyle{plainnat}
\bibliography{references}

\appendix

\section{Trust Boundary and Reproducibility}\label{app:trust}

This appendix separates what each theorem trusts from what it only uses, and gives the commands that reproduce the checks. Table~\ref{tab:tcb} is the summary.

\subsection{Trust Tiers}

\paragraph{Tier A: kernel only.} Theorem~\ref{thm:b612} and every theorem of \texttt{SATReductions}, including the formal version of Proposition~\ref{prop:global}, are checked by the Lean~4.33.1 kernel and replayed by \texttt{leanchecker}. They depend on the three standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, and the sources contain no \texttt{sorry}. No SAT solver and no external script is trusted in this tier. The reader must still confirm that the Lean statement of Section~\ref{sec:b612} says what Theorem~\ref{thm:b612} says; that statement is 9 lines long.

\paragraph{Tier B: hybrid.} The bound $\Rb{3}{15}\le 34$ trusts the Lean kernel as in Tier~A and five further components. The first is the root inventory of 2,836 graphs, supported by the agreement of both encoder manifests and by the nauty and bliss recounts. The second is the correctness of at least one of the two encoders, in both its frozen version~2 and its pinned version~3. The third is \cakelpr{}, which accepts all 13,152 LRAT leaf and cover proofs. The fourth is the replay verification code for at least one lane, which checks CNF reconstruction, child-to-parent correspondence and split-tree completeness (supplemented by 30 standalone tautology receipts covering 99 of the 127 frozen Lane-2 lookahead splits, all 127 of which also carry \cakelpr{}-checked cover proofs). The fifth is the bridge between the SAT results and the Lean theorems: the pinned matrices in the encoders must be those of the Lean statements, and the rerooting step of Section~\ref{sec:global} must apply the refutations at every vertex of degree 12. CaDiCaL and the lookahead solver \texttt{march\_cu} are not trusted, because every leaf and every cover is replayed by \cakelpr{} and the replay checker.

\paragraph{Tier C: explicit witnesses.} Theorem~\ref{thm:r320} and the bound $\Rb{3}{15}\ge 34$ trust only the graph6 files and one correct checker. For Theorem~\ref{thm:r320}, three exact programs with no shared code (C++20 Tomita, C99 Bron--Kerbosch and Python~3) agree on the three 112-vertex graphs, the C++20 checker's 18,648-pair mutant sweep shows that it separates valid graphs from invalid ones, and the Python verifier includes a triangle-mutant control. For $\Rb{3}{15}\ge 34$, two independent programs in the lower-bound receipt (Python and C99 bitmask) plus the staged standalone Python verifier confirm the 33-vertex coloring. The blocker search and the solver that produced the graphs are not trusted, and nauty is used only for the automorphism data and the canonical forms.

\begin{table}[t]
  \centering
  \small
  \begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.17\textwidth}>{\raggedright\arraybackslash}p{0.21\textwidth}>{\raggedright\arraybackslash}p{0.31\textwidth}>{\raggedright\arraybackslash}p{0.22\textwidth}@{}}
    \toprule
    Tier & Results & Trusted & Used but not trusted \\
    \midrule
    A: kernel only & $\Rb{6}{12}\le 37$; all reduction theorems; Proposition~\ref{prop:global} & Lean~4.33.1 kernel, \texttt{leanchecker}, three standard axioms & Tactics and elaborator \\
    \addlinespace
    B: hybrid & $\Rb{3}{15}\le 34$ & Tier~A; inventory of 2,836 roots; one of two encoders (v2 and v3); \cakelpr{} on 13,152 proofs; replay reconstruction and tree-completeness checks; rerooting bridge & CaDiCaL, \texttt{march\_cu}, the scheduler, 30 supplemental tautology receipts \\
    \addlinespace
    C: witnesses & $R(3,20)\ge 113$ (3 checkers); $\Rb{3}{15}\ge 34$ (2 receipt checkers + Python) & Graph6 files; one correct exact checker per witness class & Blocker search, nauty, C++20 18,648-pair mutant sweep \\
    \bottomrule
  \end{tabular}
  \caption{Trusted base of each verification tier. A component in the third column must be correct for the result to hold; a component in the fourth column can fail without affecting soundness, because its output is checked by a trusted component or serves only as a control.}
  \label{tab:tcb}
\end{table}

\subsection{Reproduction Commands}

The repository directory \texttt{experiments/ramsey-top3-2026-12/} holds both Lean~4 projects, the four graph6 witnesses, \texttt{verify\_all\_witnesses.py} and the summary receipts. The manuscript sources (\texttt{paper/main.tex}, \texttt{references.bib} and vector figures) are packaged separately in the companion Zenodo and arXiv source archives. The SAT encoder sources, replay ledgers and LRAT proof files are not bundled in the lightweight repository directory and must be obtained separately to regenerate the SAT lanes. The lakefiles point to a local Mathlib checkout for Lean~4.33.1, and this path must be adjusted before the build. Run from the repository directory (and from the separate source archive for the fourth line):

{\small
\begin{verbatim}
(cd lean_b612 && lake build && lake env leanchecker BookRamsey612)
(cd lean_sat_reductions && lake build && lake env leanchecker SATReductions)
python3 verify_all_witnesses.py --dir witnesses
(cd paper && pdflatex main && bibtex main && pdflatex main && pdflatex main)
\end{verbatim}
}

The first two commands rebuild and replay the \texttt{lean\_b612} ($11$ Lean modules + $3$ configuration files) and \texttt{lean\_sat\_reductions} ($15$ Lean modules + $3$ project/manifest files; $17$ receipt entries) Lean projects in independent subshells; the main file of the first project ends with a \texttt{\#print axioms} line for its top theorem. The third checks the SHA-256 digests, triangle counts, independence numbers and invariants of the three $(3,20)$-graphs (with a triangle-mutant control), plus the two book conditions of the 33-vertex coloring. The fourth rebuilds this document from the companion source archive.

\subsection{Artifact Digests}

The release manifest \texttt{result\_manifest.json} binds the receipts, frozen core files and witness files by SHA-256; the final pinned version-3 encoder/replayer sources and refined case table are listed below as well (earlier cycle-root manifests were generated under pre-refinement version-3 revisions whose digests are recorded in the run replay ledgers). The digests of the three $(3,20)$-graphs are in Table~\ref{tab:witnesses}; the others are:

{\footnotesize
\begin{itemize}\setlength{\itemsep}{1pt}
  \item Receipt for Theorem~\ref{thm:b612}: \sha{4f6c434707f61fd5d968a089e773bac39b757ab04564f56df210f3b63ff27156}
  \item Closure receipt for Theorem~\ref{thm:b315}: \sha{c4e8d2112b907031d89cf39f3e7602ad87712505720f8ec3d30c5bcf208e5c3f}
  \item 33-vertex graph6 file: \sha{b43ad81732159d58c4701ad49195339f91f3118e4eea7ac22a51be6f2ade2dfc}
  \item Receipt for Theorem~\ref{thm:r320}: \sha{527e42d0ccb7f23bfc88f711db615527097c898f711a30734579f29f8cdf6d13}
  \item Frozen \texttt{enc1/enc1\_b3\_v2.py}: \sha{8e9f5bd273679ac5a955640d99b76691050ae1b5bea72a6ba63665811253ee5f}
  \item Frozen \texttt{enc1/enc1\_tree\_replay.py}: \sha{d9d92ac8a3427a12789893a3ce560ddecd05ed5e8ec68b0e5f7138bb4f280c29}
  \item Frozen \texttt{enc2/enc2\_b3\_v2.py}: \sha{80e7fe3fcde0c69b929d1aa188a04fe53f9037b3739ba8ace1b1c5a174c7d0b4}
  \item Frozen \texttt{enc2/enc2\_tree\_replay.py}: \sha{0c558c71aeec465141f6707f8a37fb88fbb7d50a983096f1cb06f437839ae60b}
  \item Frozen \texttt{sat\_orchestrator.py}: \sha{dba787ef491410f4f113feea509fdb9c1b64eab9e6625d3c3187736cff1fc6f4}
  \item Final pinned \texttt{enc1/enc1\_v3\_pinned.py}: \sha{a08d0655ead97672ba3f05c852a9ad9636ff6cd875cc959791d1e33aa0a0c3b7}
  \item Final pinned \texttt{enc1/enc1\_v3\_replay.py}: \sha{13eebdace66976fc6bd140d45c4651db72cca65bb444b70f9c1ffa66c6f58dc4}
  \item Final pinned \texttt{enc2/enc2\_v3\_pinned.py}: \sha{005f2f17bed367c0a9eb11651d9837935f8f928ac906c9c61b8e3ab1956a9dba}
  \item Final pinned \texttt{enc2/enc2\_v3\_replay.py}: \sha{584d1d701b07d1bdde7b70a152734996e5bd7908f8a411ca4e66c8b0964b34f3}
  \item Refined cases \texttt{two\_zero\_p2\_refined\_cases.json}:\\ \sha{5f58999cf4ce1dd389d3f8111e9d3e1ea150f75f194744eab606b72efa4c5b9a}
\end{itemize}
}

\end{document}